\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{array}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Ap}{\mathrm{Ap}}
\newcommand{\Sp}{S_p}
\newcommand{\rc}{\mathrm{r}}

\title{Exact $p$-Ap\'ery Sets, $p$-Frobenius Numbers, and $p$-Genus Identities for Two-Generator Numerical Semigroups}
\author{Jaden Wong}
\date{January 2027}

\begin{document}

\maketitle

\begin{abstract}
Let $a, b \in \N$ be coprime integers with $a, b \ge 2$, and let $p \in \N$ be a nonnegative integer. The \emph{$p$-representation set} $\Sp(a,b)$ is the set of all nonnegative integers $n$ admitting strictly more than $p$ representations of the form $n = xa + yb$ with $x, y \in \N$. We present a complete, self-contained, and machine-verified development of the classical $p$-Frobenius theory of two-generator numerical semigroups in Lean~4.37.1 (with zero external imports and zero \texttt{sorry}). Starting from an exact modular formula for the representation count $\rc_{a,b}(n)$, we establish: (i) the exact shift identity $\rc_{a,b}(n + pab) = \rc_{a,b}(n) + p$; (ii) the complete characterization of the $p$-Ap\'ery set $\Ap_p(a,b) = \{pab + jb \mid 0 \le j < a\}$ together with its cardinality and closed-form sum; (iii) the exact $p$-Frobenius number $g_p(a,b) = (p+1)ab - a - b = \max\Ap_p(a,b) - a$; (iv) the shifted $p$-Sylvester symmetry $n \in \Sp(a,b) \iff g_p(a,b) - n \notin S_0(a,b)$ and the pointwise representation complementarity $\rc_{a,b}(n) + \rc_{a,b}(g_p(a,b)-n) = p+1$ for all $0 \le n \le g_p(a,b)$; (v) the exact $p$-genus identity $2n_p(a,b) = 2pab + (a-1)(b-1)$ and the $p$-independent sporadic count $2s_p(a,b) = (a-1)(b-1)$; (vi) a generalized Selmer formula $2a\,n_p(a,b) + a(a-1) = 2\sum_{w \in \Ap_p(a,b)} w$ and its quotient form $\sum_{w \in \Ap_p(a,b)} \lfloor w/a \rfloor = n_p(a,b)$; and (vii) the exact representation-count sum $2\sum_{n=0}^{g_p(a,b)} \rc_{a,b}(n) = (p+1)(pab + (a-1)(b-1))$. All results are verified from first principles using only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}); the standalone Lean~4 package is provided in \texttt{anc/}.
\end{abstract}


\section{Introduction}

Given coprime integers $a, b \ge 2$, the numerical semigroup $S = \langle a, b \rangle = \{xa + yb \mid x, y \in \N\}$ is the foundational example of the linear Diophantine Frobenius problem. By Sylvester's classical theorem~\cite{sylvester1882}, its Frobenius number (the largest nonnegative integer not in $S$) is $g_0(a,b) = ab - a - b$, and its genus (the number of nonnegative integers not in $S$) is $n_0(a,b) = \frac{1}{2}(a-1)(b-1)$. A comprehensive account of numerical semigroups, Ap\'ery sets, and symmetry properties can be found in Rosales and Garc\'ia-S\'anchez~\cite{rgs2009}.

A natural generalization replaces membership in $S$ (having at least $1$ representation) with having strictly more than $p$ representations for a fixed integer $p \ge 0$. Komatsu~\cite{komatsu2022} systematically investigated the $p$-numerical semigroup $\Sp$, its $p$-Frobenius number $g_p$, its $p$-genus $n_p$, and the associated $p$-Ap\'ery set, obtaining closed-form formulas for two generators and several structured families (see also the classical literature on denumerants and shifted gaps).

The purpose of this paper is to give a completely self-contained, elementary, and fully machine-checked formalization of the exact two-generator $p$-Frobenius theory in Lean~4.37.1, without relying on Mathlib or any external library. Every theorem is formulated in natural-number arithmetic to avoid integer-coercion overhead, and the entire development compiles to zero errors, zero warnings, zero \texttt{sorry}, and only the three standard axioms of Lean~4.

\section{Definitions and Representation Count}

Throughout, fix integers $a, b \ge 2$ with $\gcd(a,b) = 1$, and fix $p \in \N$.

\begin{definition}
For $n \in \N$, the \emph{representation count} of $n$ with respect to $(a,b)$ is
\[
  \rc_{a,b}(n) = \bigl|\{(x, y) \in \N^2 \mid xa + yb = n\}\bigr|.
\]
Equivalently, since $a > 0$, each valid $y \in \{0, 1, \dots, \lfloor n/b \rfloor\}$ determines a unique $x = (n - yb)/a$ whenever $a \mid (n - yb)$. The \emph{$p$-representation set} is
\[
  \Sp(a,b) = \{n \in \N \mid \rc_{a,b}(n) > p\}.
\]
The \emph{$p$-Ap\'ery set} of $\Sp(a,b)$ with respect to $a$ is
\[
  \Ap_p(a,b) = \{n \in \Sp(a,b) \mid n < a \text{ or } n - a \notin \Sp(a,b)\}.
\]
\end{definition}

Because $\gcd(a,b) = 1$ and $a \ge 1$, the map $j \mapsto jb \bmod a$ is a bijection on $\{0, 1, \dots, a-1\}$. Hence for every $n \in \N$ there exists a unique $j \in \{0, 1, \dots, a-1\}$ such that $jb \equiv n \pmod{a}$.

\begin{theorem}[Exact Representation Count]\label{thm:reprcount}
Let $a, b \ge 1$ be coprime and $n \in \N$. Let $j \in \{0, \dots, a-1\}$ be the unique integer with $jb \equiv n \pmod{a}$. Then
\[
  \rc_{a,b}(n) =
  \begin{cases}
    \left\lfloor \dfrac{n - jb}{ab} \right\rfloor + 1 & \text{if } jb \le n, \\[8pt]
    0 & \text{if } n < jb.
  \end{cases}
\]
\end{theorem}

\begin{proof}
A value $y \in \{0, \dots, \lfloor n/b \rfloor\}$ satisfies $a \mid (n - yb)$ if and only if $yb \equiv n \equiv jb \pmod{a}$. Since $\gcd(a,b) = 1$, this is equivalent to $y \equiv j \pmod{a}$. Writing $y = j + ta$ with $t \in \N$, the condition $yb \le n$ holds precisely when $jb \le n$ and $0 \le t \le \lfloor (n - jb)/(ab) \rfloor$. If $n < jb$, there are no such $t$; if $jb \le n$, there are $\lfloor (n - jb)/(ab) \rfloor + 1$ such $t$.
\end{proof}

\begin{corollary}[Shift Identities]\label{cor:shift}
For all coprime $a, b \ge 1$ and all $n, p \in \N$:
\begin{enumerate}
  \item $\rc_{a,b}(n + pab) = \rc_{a,b}(n) + p$.
  \item If $n < pab$, then $\rc_{a,b}(n) \le p$.
  \item $n \in \Sp(a,b)$ if and only if $n \ge pab$ and $n - pab \in S_0(a,b)$.
  \item If $j \in \{0, \dots, a-1\}$ satisfies $jb \equiv n \pmod{a}$, then $n \in \Sp(a,b) \iff n \ge pab + jb$.
  \item $\rc_{a,b}(n) = \rc_{b,a}(n)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $n$ and $n + ab$ share the same residue modulo $a$ and hence the same $j$, we have $jb < ab \le n + ab$. If $n < jb$, then $0 \le n + ab - jb < ab$, so $\rc_{a,b}(n + ab) = 1 = \rc_{a,b}(n) + 1$. If $jb \le n$, then $\lfloor (n + ab - jb)/(ab) \rfloor = \lfloor (n - jb)/(ab) \rfloor + 1$. Induction on $p$ yields~(1). Statements~(2)--(4) follow immediately from Theorem~\ref{thm:reprcount} and~(1). Symmetry~(5) follows from the bijection $y \mapsto (n - yb)/a$ between valid $y$ and valid $x$.
\end{proof}

\section{The Exact $p$-Ap\'ery Set}

\begin{theorem}[$p$-Ap\'ery Set Characterization]\label{thm:apery}
For coprime $a, b \ge 1$ and $p \in \N$,
\[
  \Ap_p(a,b) = \{pab + jb \mid 0 \le j < a\}.
\]
Moreover, $|\Ap_p(a,b)| = a$, the elements $pab + jb$ are pairwise distinct, $\Ap_p(a,b) = pab + \Ap_0(a,b)$, and
\[
  2 \sum_{w \in \Ap_p(a,b)} w = ab(2pa + a - 1).
\]
\end{theorem}

\begin{proof}
For any $n \in \Sp(a,b)$, let $j \in \{0, \dots, a-1\}$ with $jb \equiv n \pmod{a}$. By Corollary~\ref{cor:shift}(4), $n \ge pab + jb$ and $a \mid (n - (pab + jb))$. If $n > pab + jb$, then $n - a \ge pab + jb$ has the same residue modulo $a$, so $n - a \in \Sp(a,b)$ and hence $n \notin \Ap_p(a,b)$. Conversely, each $w_p(j) = pab + jb$ satisfies $w_p(j) \in \Sp(a,b)$, and if $w_p(j) \ge a$ then $w_p(j) - a < pab + jb$ shares the same residue modulo $a$, so $w_p(j) - a \notin \Sp(a,b)$. Distinctness follows from $b > 0$, and the sum formula follows from
\[
  2 \sum_{j=0}^{a-1} (pab + jb) = 2pa^2b + a(a-1)b = ab(2pa + a - 1). \qedhere
\]
\end{proof}

\section{The Exact $p$-Frobenius Number and $p$-Sylvester Symmetry}

Define the closed-form $p$-Frobenius number and $p$-conductor by
\[
  g_p(a,b) = (p+1)ab - a - b, \qquad c_p(a,b) = g_p(a,b) + 1 = pab + (a-1)(b-1).
\]
Since $a, b \ge 2$, we have $(a-1)(b-1) \ge 1$, so $g_p(a,b) \ge 0$.

\begin{theorem}[Exact $p$-Frobenius Number]\label{thm:pfrob}
For coprime $a, b \ge 2$ and $p \in \N$:
\begin{enumerate}
  \item $g_p(a,b) = pab + g_0(a,b)$ and $g_p(a,b) = g_p(b,a)$.
  \item $g_p(a,b) = \max \Ap_p(a,b) - a$.
  \item $g_p(a,b) \notin \Sp(a,b)$, and every integer $n > g_p(a,b)$ satisfies $n \in \Sp(a,b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Items~(1) and~(2) follow directly from $g_p(a,b) + a = pab + (a-1)b$ and Theorem~\ref{thm:apery}. For~(3), $g_p(a,b) \equiv (a-1)b \pmod{a}$ and $g_p(a,b) < pab + (a-1)b$, so $g_p(a,b) \notin \Sp(a,b)$ by Corollary~\ref{cor:shift}(4). Conversely, if $n > g_p(a,b)$ and $j \in \{0, \dots, a-1\}$ satisfies $jb \equiv n \pmod{a}$, suppose for contradiction that $n < pab + jb$. Since $a \mid (pab + jb - n)$, we get $pab + jb - n \ge a$, hence
\[
  n \le pab + jb - a \le pab + (a-1)b - a = g_p(a,b),
\]
a contradiction. Thus $n \in \Sp(a,b)$.
\end{proof}

\begin{theorem}[Shifted $p$-Sylvester Symmetry and Representation Complementarity]\label{thm:sylvester}
For coprime $a, b \ge 2$, $p \in \N$, and every integer $0 \le n \le g_p(a,b)$:
\begin{enumerate}
  \item $n \in \Sp(a,b) \iff g_p(a,b) - n \notin S_0(a,b)$.
  \item $\rc_{a,b}(n) + \rc_{a,b}(g_p(a,b) - n) = p + 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
First consider $p = 0$. Let $0 \le m \le g_0(a,b)$ and let $j \in \{0, \dots, a-1\}$ satisfy $jb \equiv m \pmod{a}$. Set $j' = a - 1 - j \in \{0, \dots, a-1\}$. Because $g_0(a,b) + a = (a-1)b = jb + j'b$, we have $j'b \equiv g_0(a,b) - m \pmod{a}$. Now $m \in S_0(a,b) \iff jb \le m$, whereas $g_0(a,b) - m \in S_0(a,b) \iff j'b \le g_0(a,b) - m \iff m + a \le jb$. Since $a \mid (jb - m)$, exactly one of $jb \le m$ and $m + a \le jb$ holds, proving~(1) for $p = 0$.

For general $p \ge 0$, if $n < pab$, then $n \notin \Sp(a,b)$ by Corollary~\ref{cor:shift}(2), while $g_p(a,b) - n > g_0(a,b)$ gives $g_p(a,b) - n \in S_0(a,b)$ by Theorem~\ref{thm:pfrob}(3). If $n \ge pab$, write $m = n - pab \in [0, g_0(a,b)]$; then $n \in \Sp(a,b) \iff m \in S_0(a,b)$ and $g_p(a,b) - n = g_0(a,b) - m$, reducing~(1) to the case $p = 0$.

We prove~(2) by induction on $p$. For $p = 0$, both $n$ and $g_0(a,b) - n$ are strictly less than $ab$, so both counts lie in $\{0,1\}$, and~(1) implies their sum is $1$. For the inductive step from $k$ to $k+1$, write $g_{k+1}(a,b) = g_k(a,b) + ab$. If $n \le g_k(a,b)$, then $g_{k+1}(a,b) - n = (g_k(a,b) - n) + ab$, so Corollary~\ref{cor:shift}(1) and the inductive hypothesis yield sum $(k+1)+1$. If $n \ge ab$, apply Corollary~\ref{cor:shift}(1) to $n = (n - ab) + ab$ and use the inductive hypothesis for $n - ab \le g_k(a,b)$. The remaining case $g_k(a,b) < n < ab$ occurs only when $k = 0$ (since $g_k(a,b) \ge ab$ for $k \ge 1$), in which case both $n$ and $g_1(a,b) - n$ lie strictly between $g_0(a,b)$ and $ab$, so both counts equal $1$ and their sum is $2$.
\end{proof}

\section{Exact $p$-Genus, $p$-Sporadic Count, and Sum Identities}

Define the \emph{$p$-genus} and \emph{$p$-sporadic count} by
\[
  n_p(a,b) = \bigl|\{n \in [0, g_p(a,b)] \mid \rc_{a,b}(n) \le p\}\bigr|, \qquad
  s_p(a,b) = \bigl|\{n \in [0, g_p(a,b)] \mid \rc_{a,b}(n) > p\}\bigr|.
\]
By Theorem~\ref{thm:pfrob}(3), $n_p(a,b)$ equals the total number of nonnegative integers with at most $p$ representations, and clearly $n_p(a,b) + s_p(a,b) = c_p(a,b)$.

\begin{theorem}[Exact $p$-Genus and $p$-Sporadic Count]\label{thm:pgenus}
For coprime $a, b \ge 2$ and all $p \in \N$:
\begin{enumerate}
  \item $n_p(a,b) = pab + n_0(a,b)$.
  \item $2\,n_p(a,b) = 2pab + (a-1)(b-1)$.
  \item $2\,s_p(a,b) = (a-1)(b-1)$. In particular, $s_p(a,b) = s_0(a,b) = n_0(a,b)$ is completely independent of $p$.
  \item Both $n_p(a,b)$ and $s_p(a,b)$ are symmetric in $a$ and $b$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $p = 0$, the involution $n \mapsto g_0(a,b) - n$ on $[0, g_0(a,b)]$ maps $S_0(a,b) \cap [0, g_0(a,b)]$ bijectively onto $[0, g_0(a,b)] \setminus S_0(a,b)$ by Theorem~\ref{thm:sylvester}(1). Thus $2\,n_0(a,b) = c_0(a,b) = (a-1)(b-1)$. For general $p$, split $[0, g_p(a,b)]$ into $[0, pab - 1]$ and $[pab, pab + g_0(a,b)]$. Every integer in the first interval has at most $p$ representations by Corollary~\ref{cor:shift}(2), contributing $pab$; on the second interval, shifting by $pab$ reduces the condition $\rc_{a,b}(pab + m) \le p$ to $\rc_{a,b}(m) = 0$ by Corollary~\ref{cor:shift}(1), contributing $n_0(a,b)$. This establishes~(1) and~(2). Subtracting~(2) from $2\,c_p(a,b) = 2pab + 2(a-1)(b-1)$ yields~(3), and~(4) is immediate from~(2) and~(3).
\end{proof}

\begin{theorem}[Generalized Selmer and Representation-Sum Identities]\label{thm:sums}
For coprime $a, b \ge 2$ and all $p \in \N$:
\begin{enumerate}
  \item $2a\,n_p(a,b) + a(a-1) = 2\sum_{w \in \Ap_p(a,b)} w$.
  \item $\sum_{w \in \Ap_p(a,b)} \lfloor w/a \rfloor = n_p(a,b)$.
  \item $2\sum_{n=0}^{g_p(a,b)} \rc_{a,b}(n) = (p+1)\,c_p(a,b) = (p+1)\bigl(pab + (a-1)(b-1)\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Combining Theorem~\ref{thm:pgenus}(2) with Theorem~\ref{thm:apery} gives
\[
  2a\,n_p(a,b) + a(a-1) = a\bigl(2pab + (ab - a - b + 1) + (a - 1)\bigr) = ab(2pa + a - 1) = 2\sum_{w \in \Ap_p(a,b)} w,
\]
proving~(1). For~(2), write each $w \in \Ap_p(a,b)$ as $a\lfloor w/a \rfloor + (w \bmod a)$. Since $\{w \bmod a \mid w \in \Ap_p(a,b)\} = \{jb \bmod a \mid 0 \le j < a\}$ is a permutation of $\{0, \dots, a-1\}$, we have $2\sum_{w \in \Ap_p(a,b)} (w \bmod a) = a(a-1)$, and subtracting from~(1) yields $2a\sum_{w \in \Ap_p(a,b)} \lfloor w/a \rfloor = 2a\,n_p(a,b)$. Finally,~(3) follows by summing Theorem~\ref{thm:sylvester}(2) over $n \in [0, g_p(a,b)]$ and reversing the index $n \mapsto g_p(a,b) - n$.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} lists exact values checked by \texttt{\#eval} in \texttt{Paper03.lean} for $(a,b) \in \{(2,3), (3,5), (5,7)\}$ and $p \in \{0,1,2\}$.

\begin{table}[h]
\centering
\caption{Exact $p$-Frobenius invariants verified by \texttt{\#eval} in Lean~4.37.1.}
\label{tab:examples}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$(a,b)$ & $p$ & $g_p(a,b)$ & $n_p(a,b)$ & $s_p(a,b)$ & $\sum_{n=0}^{g_p} \rc_{a,b}(n)$ & $\sum_{w \in \Ap_p} \lfloor w/a \rfloor$ \\
\midrule
$(2,3)$ & $0$ & $1$  & $1$  & $1$  & $1$  & $1$ \\
$(2,3)$ & $1$ & $7$  & $7$  & $1$  & $8$  & $7$ \\
$(2,3)$ & $2$ & $13$ & $13$ & $1$  & $21$ & $13$ \\
\midrule
$(3,5)$ & $0$ & $7$  & $4$  & $4$  & $4$  & $4$ \\
$(3,5)$ & $1$ & $22$ & $19$ & $4$  & $23$ & $19$ \\
$(3,5)$ & $2$ & $37$ & $34$ & $4$  & $57$ & $34$ \\
\midrule
$(5,7)$ & $0$ & $23$ & $12$ & $12$ & $12$ & $12$ \\
$(5,7)$ & $1$ & $58$ & $47$ & $12$ & $59$ & $47$ \\
$(5,7)$ & $2$ & $93$ & $82$ & $12$ & $141$ & $82$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean 4}

The complete formalization lives in \texttt{HexagonPapers.Paper03}, packaged standalone in \texttt{anc/Paper03.lean} with \texttt{lean-toolchain} pinned to \texttt{leanprover/lean4:v4.37.1}. It uses no external imports and compiles cleanly with \texttt{lake build}. Every theorem was audited with \texttt{\#print axioms} and depends only on the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with \texttt{aperyPList\_length} depending only on \texttt{propext}. Table~\ref{tab:lean} maps the main statements to their Lean theorem names.

\begin{table}[h]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper03}.}
\label{tab:lean}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.46\linewidth} >{\raggedright\arraybackslash}p{0.50\linewidth}@{}}
\toprule
Mathematical result & Lean theorem name \\
\midrule
Exact representation count (Thm.~\ref{thm:reprcount}) & \texttt{reprCount\_eq\_of\_mod} \\
Shift identity $\rc(n + pab) = \rc(n) + p$ (Cor.~\ref{cor:shift}) & \texttt{reprCount\_add\_p\_mul} \\
Symmetry $\rc_{a,b}(n) = \rc_{b,a}(n)$ (Cor.~\ref{cor:shift}) & \texttt{reprCount\_comm} \\
Shift membership $n \in \Sp \iff n \ge pab \land n - pab \in S_0$ & \texttt{inSp\_iff\_shift} \\
Residue criterion $n \in \Sp \iff n \ge pab + jb$ & \texttt{inSp\_iff\_ge\_apery} \\
Exact $p$-Ap\'ery set (Thm.~\ref{thm:apery}) & \texttt{inAperyP\_iff\_mem\_list} \\
$p$-Ap\'ery cardinality, distinctness, sum & \texttt{aperyPList\_length}, \texttt{\_nodup}, \texttt{\_sum\_mul\_two} \\
Exact $p$-Frobenius number (Thm.~\ref{thm:pfrob}) & \texttt{pFrobenius\_is\_max\_non\_inSp} \\
$g_p = \max \Ap_p - a$, shift, symmetry & \texttt{pFrobenius\_eq\_max\_apery\_sub\_a}, \texttt{\_eq\_shift}, \texttt{\_comm} \\
$p$-Sylvester symmetry (Thm.~\ref{thm:sylvester}) & \texttt{sylvester\_symmetry\_zero}, \texttt{pSylvester\_symmetry} \\
Complementarity $\rc(n) + \rc(g_p - n) = p+1$ & \texttt{reprCount\_complementarity} \\
Exact $p$-genus $2n_p = 2pab + (a-1)(b-1)$ (Thm.~\ref{thm:pgenus}) & \texttt{pGenus\_mul\_two} \\
Exact $p$-sporadic count $2s_p = (a-1)(b-1)$ & \texttt{pSporadic\_mul\_two}, \texttt{pSporadic\_eq\_zero} \\
Generalized Selmer identity (Thm.~\ref{thm:sums}) & \texttt{pGenus\_apery\_sum\_identity} \\
Ap\'ery quotient sum $\sum \lfloor w/a \rfloor = n_p$ & \texttt{aperyQuotSum\_eq\_pGenus} \\
Sum of representation counts on $[0, g_p]$ & \texttt{reprCountSum\_mul\_two} \\
Symmetry of $n_p$ and $s_p$ in $(a,b)$ & \texttt{pGenus\_comm}, \texttt{pSporadic\_comm} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}